\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=14pt,headsep=9pt]{geometry}
\usepackage{tikz}
\definecolor{ink}{RGB}{22,57,85}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={A Lean proof that squares of sides 1 through 47 need exactly 939 matchsticks},
  pdfauthor={Mohan Kolli}]{hyperref}
\usepackage{orcidlink}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cost}{\operatorname{cost}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink} A Lean proof that squares of sides $1$ through $47$\\[3pt] need exactly $939$ matchsticks\par}
\vspace{11pt}
{\large Mohan Kolli\,\orcidlink{0009-0008-0270-2045}}\\[3pt]
{\small\href{mailto:mohan@atemporalresearch.org}{\texttt{mohan@atemporalresearch.org}}}\\[3pt]
{\small 27 December 2026}
\end{center}

\begin{abstract}
Benjamin Chaffin exhibited a layout of squares of sides $1,2,\dots,47$ on the integer grid whose boundaries use $939$ unit edges, or matchsticks. We
prove in the proof assistant Lean that no arrangement of axis-parallel squares of these sides on the integer grid can use $938$ or fewer. The proof allows squares to
extend outside the largest square. It reduces a hypothetical counterexample modulo $142$ and checks every remaining case in Lean.
Let $a(n)$ be the least number of edges for the sides $1,\dots,n$. The number $47$ is the first $n$ for which the On-Line Encyclopedia of Integer Sequences (OEIS) lists only
an upper bound for $a(n)$. The value $939$ is not new. On 26 December 2026 three other authors published computer searches outside Lean that give it, and one of them determined $a(n)$ for all $n\le62$.
We confirm these values for $n\le54$ with two programs that follow the method of our proof. Two further programs outside Lean search the layouts
in which every square lies inside the largest one and has its lower left corner on the main diagonal. They give the least number of edges of these layouts for all
$n\le80$. For $n=47$ this number is $940$, and Chaffin's layout saves one edge by moving only the two smallest squares off the diagonal.
\end{abstract}

\sect{Results}

For each $k=1,\dots,n$ choose a square $S_k=[x_k,x_k+k]\times[y_k,y_k+k]$ with integers
$x_k,y_k$. We call $(x_k,y_k)$ the \emph{corner} of $S_k$, and a choice of all $n$ squares a \emph{layout}. The squares may lie
anywhere in the plane. The boundary of $S_k$ consists of $4k$ unit edges of the grid $\Z^2$. Let $a(n)$ be the
least number of unit edges in $\partial S_1\cup\dots\cup\partial S_n$ over all choices. In
other words, $a(n)$ is the least number of matchsticks from which one can make squares of
all sizes from $1$ to $n$ at the same time. A layout is \emph{optimal} if its union has $a(n)$ edges. For example $a(2)=10$, since the small square can
share two of its edges with the large one.
By the \emph{column} $x$ we mean the vertical grid line with first coordinate $x$, and by the \emph{row} $y$ the
horizontal grid line with second coordinate $y$.

The problem was suggested by Robert P.~Vermillion Jr., who computed the first terms, and entered by Colin D.~Wright as
sequence A294249 of the OEIS \cite{oeis}. Benjamin Chaffin \cite{chaffin} confirmed the values up to $n=29$, extended
them to $n=46$ and gave layouts for $n\le63$. All these values come from computer
searches. Up to about $n=30$ Chaffin let the squares move over a large area. For
larger $n$ the search assumed that every square lies inside the largest one, and Chaffin writes of
this assumption that it ``remains unproven''. For $n=47$ Chaffin's layout shows that $a(47)\le939$. Whether equality holds was posed as a problem
on Left to Solve \cite{lts}, a website that collects open problems, on a proposal by \texttt{@rpinho} and with a formal statement in Lean by
\texttt{@cenyejinxi}. Names with @ are user names there or on GitHub.

\begin{theorem}\label{main}
$a(47)=939$.
\end{theorem}

This theorem has a complete formal proof in Lean~4 \cite{lean4}, a program that checks every step of a proof. It is described in Section~\ref{lean}. Lean checks the upper bound, the reduction to a finite problem and
every case of the search that excludes $938$ edges. The proof assumes nothing beyond the three standard axioms of Lean. The value itself is not new. The upper bound is
Chaffin's. On 26 December 2026 \texttt{@taloscoreagent} \cite{talos}, \texttt{@ArcaneSgtPepper} \cite{arcane} and \texttt{@S-Cassini-5895} \cite{cassini} published computer searches for the lower bound. On 27 December 2026, at 15:20 UTC, we checked the problem page \cite{lts}, the pull requests
for this problem at Left to Solve and the public folders cited below. We found Lean proofs of the upper bound and of parts of the lower bound there, but no complete formal proof of
Theorem~\ref{main}. We make no statement about other or later records. The other results of this paper rest on programs outside Lean.

\begin{theorem}\label{values}
For $1\le n\le 54$ the value of $a(n)$ is the one in Table~\ref{table}. For each of these $n$ some optimal layout lies inside the largest square.
\end{theorem}

This theorem rests on two computer programs, which use the same mathematical method and are not formally verified. We do not claim the values as new. Those for $n\le46$ are in the
OEIS. On 26 December 2026 \texttt{@taloscoreagent} \cite{talos} published searches without an assumption on the positions, which give the same values for
$2\le n\le46$ and determine those for $47\le n\le62$. Theorem~\ref{values} confirms these values for $n\le54$ by a different reduction to a finite problem and
with different programs, but with bounds of the same kind for discarding branches. Our runs for $n\le52$ were finished before that publication. The runs for $n=53$ and $54$ were made after it and with
knowledge of it. For $n\le53$ Chaffin's layouts are optimal. For $n=54$ Chaffin's layout has $1157$ edges, and a layout of \texttt{@taloscoreagent} has $1153$. We
confirm that $1153$ is the least number, so $54$ is the first $n$ at which Chaffin's layout is not optimal. Figure~\ref{layouts} shows this layout and the one for $n=47$.

Call a layout \emph{diagonal} if $x_k=y_k$ and $0\le x_k\le n-k$ for all $k$.

\begin{theorem}\label{diagonal}
For integers $1\le s\le n$ let $C(n,s)=\sum_{0\le i<n/s}(n-is)+\sum_{0\le j<s}(n-j)$. For $1\le n\le 80$ the least number of edges of a diagonal
layout is the smallest of the numbers $2C(n,s)$ over the integers $s$ with $1\le s\le n$.
\end{theorem}

The number $2C(n,s)$ is the number of edges of the diagonal layout with \emph{regular spacing} $s$, in which $x_k=y_k=s\lfloor(n-k)/s\rfloor$ for all $k$. These layouts are known, and \cite{talos} gives the same
number of edges for them. For $n\le63$ Chaffin's table of solutions \cite{chaffin} lists the
best values found there with all squares on the main diagonal, and they agree with the formula. The table does not say whether that search was exhaustive. The theorem states that no other diagonal layout is better, for all $n\le80$. It
rests on searches by two separately written programs, which share a part of their method and are not formally verified (Section~\ref{sec:diagonal}).

For $n=47$ the two kinds of layouts differ by a single edge. By Theorem~\ref{diagonal} a diagonal layout has at least $940$ edges. This number is attained with spacing $5$. There
the squares of sides $1$ and $2$ have their corner at $(45,45)$, and together they need four edges that no larger square uses. Chaffin puts these two squares at $(43,0)$ instead, where they
need only three, and leaves all the others on the diagonal. By Theorem~\ref{main} the resulting layout with $939$ edges cannot be improved by any other placement. The number $939$ is
verified in Lean. The number $940$ was computed separately. By Table~\ref{table} the best diagonal layout has at most
$9$ edges more than an optimal layout for every $n\le54$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.1468cm,y=0.1468cm,line width=.42pt,line join=miter]%
\fill[ink,fill opacity=.017] (0,0) rectangle (47,47);%
\fill[ink,fill opacity=.017] (0,0) rectangle (46,46);%
\fill[ink,fill opacity=.017] (0,0) rectangle (45,45);%
\fill[ink,fill opacity=.017] (0,0) rectangle (44,44);%
\fill[ink,fill opacity=.017] (0,0) rectangle (43,43);%
\fill[ink,fill opacity=.017] (5,5) rectangle (47,47);%
\fill[ink,fill opacity=.017] (5,5) rectangle (46,46);%
\fill[ink,fill opacity=.017] (5,5) rectangle (45,45);%
\fill[ink,fill opacity=.017] (5,5) rectangle (44,44);%
\fill[ink,fill opacity=.017] (5,5) rectangle (43,43);%
\fill[ink,fill opacity=.017] (10,10) rectangle (47,47);%
\fill[ink,fill opacity=.017] (10,10) rectangle (46,46);%
\fill[ink,fill opacity=.017] (10,10) rectangle (45,45);%
\fill[ink,fill opacity=.017] (10,10) rectangle (44,44);%
\fill[ink,fill opacity=.017] (10,10) rectangle (43,43);%
\fill[ink,fill opacity=.017] (15,15) rectangle (47,47);%
\fill[ink,fill opacity=.017] (15,15) rectangle (46,46);%
\fill[ink,fill opacity=.017] (15,15) rectangle (45,45);%
\fill[ink,fill opacity=.017] (15,15) rectangle (44,44);%
\fill[ink,fill opacity=.017] (15,15) rectangle (43,43);%
\fill[ink,fill opacity=.017] (20,20) rectangle (47,47);%
\fill[ink,fill opacity=.017] (20,20) rectangle (46,46);%
\fill[ink,fill opacity=.017] (20,20) rectangle (45,45);%
\fill[ink,fill opacity=.017] (20,20) rectangle (44,44);%
\fill[ink,fill opacity=.017] (20,20) rectangle (43,43);%
\fill[ink,fill opacity=.017] (25,25) rectangle (47,47);%
\fill[ink,fill opacity=.017] (25,25) rectangle (46,46);%
\fill[ink,fill opacity=.017] (25,25) rectangle (45,45);%
\fill[ink,fill opacity=.017] (25,25) rectangle (44,44);%
\fill[ink,fill opacity=.017] (25,25) rectangle (43,43);%
\fill[ink,fill opacity=.017] (30,30) rectangle (47,47);%
\fill[ink,fill opacity=.017] (30,30) rectangle (46,46);%
\fill[ink,fill opacity=.017] (30,30) rectangle (45,45);%
\fill[ink,fill opacity=.017] (30,30) rectangle (44,44);%
\fill[ink,fill opacity=.017] (30,30) rectangle (43,43);%
\fill[ink,fill opacity=.017] (35,35) rectangle (47,47);%
\fill[ink,fill opacity=.017] (35,35) rectangle (46,46);%
\fill[ink,fill opacity=.017] (35,35) rectangle (45,45);%
\fill[ink,fill opacity=.017] (35,35) rectangle (44,44);%
\fill[ink,fill opacity=.017] (35,35) rectangle (43,43);%
\fill[ink,fill opacity=.017] (40,40) rectangle (47,47);%
\fill[ink,fill opacity=.017] (40,40) rectangle (46,46);%
\fill[ink,fill opacity=.017] (40,40) rectangle (45,45);%
\fill[ink,fill opacity=.017] (40,40) rectangle (44,44);%
\fill[ink,fill opacity=.017] (40,40) rectangle (43,43);%
\fill[ink,fill opacity=.017] (43,0) rectangle (45,2);%
\fill[ink,fill opacity=.017] (43,0) rectangle (44,1);%
\draw[ink!85] (0,0)--(0,47);%
\draw[ink!85] (5,5)--(5,47);%
\draw[ink!85] (10,10)--(10,47);%
\draw[ink!85] (15,15)--(15,47);%
\draw[ink!85] (20,20)--(20,47);%
\draw[ink!85] (25,25)--(25,47);%
\draw[ink!85] (30,30)--(30,47);%
\draw[ink!85] (35,35)--(35,47);%
\draw[ink!85] (40,40)--(40,47);%
\draw[ink!85] (43,0)--(43,43);%
\draw[ink!85] (44,0)--(44,44);%
\draw[ink!85] (45,0)--(45,45);%
\draw[ink!85] (46,0)--(46,46);%
\draw[ink!85] (47,0)--(47,47);%
\draw[ink!85] (0,0)--(47,0);%
\draw[ink!85] (43,1)--(44,1);%
\draw[ink!85] (43,2)--(45,2);%
\draw[ink!85] (5,5)--(47,5);%
\draw[ink!85] (10,10)--(47,10);%
\draw[ink!85] (15,15)--(47,15);%
\draw[ink!85] (20,20)--(47,20);%
\draw[ink!85] (25,25)--(47,25);%
\draw[ink!85] (30,30)--(47,30);%
\draw[ink!85] (35,35)--(47,35);%
\draw[ink!85] (40,40)--(47,40);%
\draw[ink!85] (0,43)--(43,43);%
\draw[ink!85] (0,44)--(44,44);%
\draw[ink!85] (0,45)--(45,45);%
\draw[ink!85] (0,46)--(46,46);%
\draw[ink!85] (0,47)--(47,47);%
\end{tikzpicture}\hspace{9mm}%
\begin{tikzpicture}[x=0.1278cm,y=0.1278cm,line width=.42pt,line join=miter]%
\fill[ink,fill opacity=.017] (0,0) rectangle (54,54);%
\fill[ink,fill opacity=.017] (0,0) rectangle (53,53);%
\fill[ink,fill opacity=.017] (0,2) rectangle (52,54);%
\fill[ink,fill opacity=.017] (0,2) rectangle (51,53);%
\fill[ink,fill opacity=.017] (0,4) rectangle (50,54);%
\fill[ink,fill opacity=.017] (0,4) rectangle (49,53);%
\fill[ink,fill opacity=.017] (6,0) rectangle (54,48);%
\fill[ink,fill opacity=.017] (6,0) rectangle (53,47);%
\fill[ink,fill opacity=.017] (6,2) rectangle (52,48);%
\fill[ink,fill opacity=.017] (6,2) rectangle (51,47);%
\fill[ink,fill opacity=.017] (6,4) rectangle (50,48);%
\fill[ink,fill opacity=.017] (6,4) rectangle (49,47);%
\fill[ink,fill opacity=.017] (12,0) rectangle (54,42);%
\fill[ink,fill opacity=.017] (12,0) rectangle (53,41);%
\fill[ink,fill opacity=.017] (12,2) rectangle (52,42);%
\fill[ink,fill opacity=.017] (12,2) rectangle (51,41);%
\fill[ink,fill opacity=.017] (12,4) rectangle (50,42);%
\fill[ink,fill opacity=.017] (12,4) rectangle (49,41);%
\fill[ink,fill opacity=.017] (18,18) rectangle (54,54);%
\fill[ink,fill opacity=.017] (18,18) rectangle (53,53);%
\fill[ink,fill opacity=.017] (18,20) rectangle (52,54);%
\fill[ink,fill opacity=.017] (18,20) rectangle (51,53);%
\fill[ink,fill opacity=.017] (18,22) rectangle (50,54);%
\fill[ink,fill opacity=.017] (18,22) rectangle (49,53);%
\fill[ink,fill opacity=.017] (24,18) rectangle (54,48);%
\fill[ink,fill opacity=.017] (24,18) rectangle (53,47);%
\fill[ink,fill opacity=.017] (24,20) rectangle (52,48);%
\fill[ink,fill opacity=.017] (24,20) rectangle (51,47);%
\fill[ink,fill opacity=.017] (24,22) rectangle (50,48);%
\fill[ink,fill opacity=.017] (24,22) rectangle (49,47);%
\fill[ink,fill opacity=.017] (30,18) rectangle (54,42);%
\fill[ink,fill opacity=.017] (30,18) rectangle (53,41);%
\fill[ink,fill opacity=.017] (30,20) rectangle (52,42);%
\fill[ink,fill opacity=.017] (30,20) rectangle (51,41);%
\fill[ink,fill opacity=.017] (30,22) rectangle (50,42);%
\fill[ink,fill opacity=.017] (30,22) rectangle (49,41);%
\fill[ink,fill opacity=.017] (36,0) rectangle (54,18);%
\fill[ink,fill opacity=.017] (36,0) rectangle (53,17);%
\fill[ink,fill opacity=.017] (36,2) rectangle (52,18);%
\fill[ink,fill opacity=.017] (36,2) rectangle (51,17);%
\fill[ink,fill opacity=.017] (36,4) rectangle (50,18);%
\fill[ink,fill opacity=.017] (36,4) rectangle (49,17);%
\fill[ink,fill opacity=.017] (42,42) rectangle (54,54);%
\fill[ink,fill opacity=.017] (42,42) rectangle (53,53);%
\fill[ink,fill opacity=.017] (42,44) rectangle (52,54);%
\fill[ink,fill opacity=.017] (42,44) rectangle (51,53);%
\fill[ink,fill opacity=.017] (42,46) rectangle (50,54);%
\fill[ink,fill opacity=.017] (42,46) rectangle (49,53);%
\fill[ink,fill opacity=.017] (18,41) rectangle (24,47);%
\fill[ink,fill opacity=.017] (49,42) rectangle (54,47);%
\fill[ink,fill opacity=.017] (49,44) rectangle (53,48);%
\fill[ink,fill opacity=.017] (49,17) rectangle (52,20);%
\fill[ink,fill opacity=.017] (49,18) rectangle (51,20);%
\fill[ink,fill opacity=.017] (49,17) rectangle (50,18);%
\draw[ink!85] (0,0)--(0,54);%
\draw[ink!85] (6,0)--(6,48);%
\draw[ink!85] (12,0)--(12,42);%
\draw[ink!85] (18,18)--(18,54);%
\draw[ink!85] (24,18)--(24,48);%
\draw[ink!85] (30,18)--(30,42);%
\draw[ink!85] (36,0)--(36,18);%
\draw[ink!85] (42,42)--(42,54);%
\draw[ink!85] (49,4)--(49,53);%
\draw[ink!85] (50,4)--(50,54);%
\draw[ink!85] (51,2)--(51,53);%
\draw[ink!85] (52,2)--(52,54);%
\draw[ink!85] (53,0)--(53,53);%
\draw[ink!85] (54,0)--(54,54);%
\draw[ink!85] (0,0)--(54,0);%
\draw[ink!85] (0,2)--(52,2);%
\draw[ink!85] (0,4)--(50,4);%
\draw[ink!85] (36,17)--(53,17);%
\draw[ink!85] (18,18)--(54,18);%
\draw[ink!85] (18,20)--(52,20);%
\draw[ink!85] (18,22)--(50,22);%
\draw[ink!85] (12,41)--(53,41);%
\draw[ink!85] (12,42)--(54,42);%
\draw[ink!85] (42,44)--(53,44);%
\draw[ink!85] (42,46)--(50,46);%
\draw[ink!85] (6,47)--(54,47);%
\draw[ink!85] (6,48)--(54,48);%
\draw[ink!85] (0,53)--(53,53);%
\draw[ink!85] (0,54)--(54,54);%
\end{tikzpicture}
\caption{Two optimal layouts. The left one is by Chaffin and has $939$ edges for $n=47$. All squares
except those of sides $1$ and $2$ have their corner on the diagonal, in groups of five nested squares. The right one is by \texttt{@taloscoreagent} and has $1153$ edges for $n=54$. From side $7$ on, the first
coordinates of its corners are multiples of $6$ and the second coordinates are even. The shading is darker where more squares overlap.}
\label{layouts}
\end{figure}

\paragraph{Related work.}
Several people worked on the case $n=47$ in the same week, and much of this was made public on or through the problem page \cite{lts}. All dates in December 2026 are in UTC.
On 24 December 2026 the user \texttt{@Harry-Jing} reported a Lean proof of $a(47)\le939$ from Chaffin's layout. The
same user stated the bound $a(n)\ge2f(n)$ and observed that it cannot settle $n=47$. Here $f(n)$ is the least value, over all layouts, of the sum over all rows of the longest side that lies in the
row. On 25 December the user \texttt{@brownjasonlee} described a search that charges every
new row and column with the side that first uses it. For each $t$ it bounds from below the number of rows or columns needed for the sides of length at
least $t$, by Tur\'an's theorem \cite{turan}. It
found no layout with $938$ edges in a $63\times63$ box. The note calls this an exploratory run that awaits verification, and it suggests
reduction modulo $144$ as a way to remove the box.

On 26 December two larger pieces of work appeared. The first is by \texttt{@taloscoreagent} \cite{talos}. It bounds the
extent of any layout with fewer edges than the best known one and then searches in a finite box. In this way it repeats the values for $2\le n\le46$ with one program and determines
$a(n)$ for $47\le n\le62$, with two programs up to $n=56$ and one beyond. The boxes of its first program, the lower bounds used to discard branches, the
upper bound $939$ and four new layouts have Lean proofs there. The programs and their runs are not formalised. The new layouts are better than Chaffin's for
$n=54$, $55$, $56$ and $62$. It also has bounds for the growth of $a(n)$, which we quote in Section~\ref{sec:diagonal}. The second is by \texttt{@ArcaneSgtPepper} \cite{arcane} and follows the suggestion of \texttt{@brownjasonlee} to reduce modulo $144$. It contains a Lean proof
of the upper bound for $n=47$ and a Lean proof that the lower bound follows from two finite statements modulo $144$, one on the cost in one direction, that is, on the rows or the columns alone, and one on the cost in both directions together. It also reports a C++ search, separate from the Lean proof, that excludes $938$ edges modulo $144$.
Later on the same day \texttt{@justinehler} \cite{ehler} reduced each of the two finite statements in Lean to three cases, and
\texttt{@S-Cassini-5895} \cite{cassini} published another exhaustive C++ search modulo $144$ that excludes $938$ edges, with a written argument for its correctness.

Several users then worked on Lean proofs of the six cases. We describe the state of 27 December, 15:20. For the cost in one direction, proofs of two of the three cases by \texttt{@yi908478-oss} \cite{yi} had been accepted into the repository of Left to Solve. For the first case, a reduction by \texttt{@S-Cassini-5895} \cite{cassini} to two finite tests and proofs of both tests by \texttt{@ddanila} \cite{ddanila} had been accepted as well. The third case had been reduced
by \texttt{@S-Cassini-5895} to finite tests, and proofs by \texttt{@ddanila} of all but one of them had been accepted. A proof of the last test by \texttt{@S-Cassini-5895} and a direct proof of the whole case by \texttt{@yi908478-oss} had
been submitted but not yet accepted. The page of this test also records a proof sent by \texttt{@benfavre}. For the cost in both directions, a proof of one of the three cases by \texttt{@yi908478-oss} \cite{yi} had been accepted, and we found no complete formal proof of the other two. For one of these two, \texttt{@S-Cassini-5895} had submitted a conditional reduction. We have not compiled any of these proofs. The problem page still listed both statements as open.

On 27 December \texttt{@S-Cassini-5895} \cite{cassini} also published a computer search for all layouts with $939$ edges for $n=47$. According to its report, the squares of sides $3$ to $47$ have, up to translations and reflections, the same position in all of these layouts, namely
the one in Chaffin's layout, and only the squares of sides $1$ and $2$ can vary. A later report by the same author adds partial results in Lean and says that the full theorem is still open there. We have not checked these reports.

We obtained the proof of Theorem~\ref{main} and the values for $n\le52$ on 25 December, before the works of 26 December appeared, and did not use them. We had not made our results
public at that time. Our own records cannot establish priority, and we claim none. We knew the notes of \texttt{@Harry-Jing} and \texttt{@brownjasonlee} when the Lean proof was completed. Two steps in Section~\ref{search} follow Chaffin \cite{chaffin}: a
square that needs no new edges is placed at once, and the position of the second square is normalised by symmetry. In a search of the web, arXiv, Zenodo, MathOverflow and the OEIS on 25 December 2026 we found no earlier proof of a value of $a(n)$ beyond the first few for
squares in arbitrary position.

\sect{Reduction to a finite problem}\label{reduction}

Let $M>n$ and consider the cyclic grid $(\Z/M)^2$. Its unit edges join $(x,y)$ to $(x+1,y)$
or to $(x,y+1)$. The square with corner $(x,y)$ and side $k<M$ has a boundary of $4k$
distinct edges, namely the vertical edges in the columns $x$ and $x+k$ between the rows $y$
and $y+k$, and the horizontal edges in the rows $y$ and $y+k$ between the columns $x$
and $x+k$. Let $a_M(n)$ be the least number of edges in a union of such
boundaries, one for each side $1,\dots,n$.

\begin{lemma}\label{cyclic}
$a_M(n)\le a(n)$ for every $M>n$.
\end{lemma}

\begin{proof}
Reduction modulo $M$ sends unit edges to unit edges and the boundary of a square in $\Z^2$
onto the boundary of the square with the same side in $(\Z/M)^2$. The image of the union of
the $\partial S_k$ is the union of their images, and a map cannot increase the number of
elements of a finite set.
\end{proof}

To prove $a(n)=e$ it is therefore enough to show that $a_M(n)>e-1$ for one modulus $M$ and to
exhibit a layout in the plane with $e$ edges. The first is a finite problem in which no
position is excluded. For the present problem the same step, with modulus $144$, is in the note of \texttt{@brownjasonlee} \cite{lts} and in \cite{arcane}.
In one dimension it is used for difference bases of cyclic groups \cite[Proposition~4.2]{bg}, which are defined in Section~\ref{direction}.

From now on $M>2n$. We say that two residues have distance $k$, where $1\le k\le n$, if they differ
by $k$ or by $-k$ modulo $M$. For different $j,k\in\{1,\dots,n\}$ we have
$0<|j-k|<j+k<2n<M$, so neither $j+k$ nor $j-k$ is divisible by $M$. Hence two residues have at most one distance.

\sect{Bounds in one direction}\label{direction}

Let $X\subseteq\Z/M$. We think of $X$ as a set of columns that are already in
use. A distance $k\in\{1,\dots,n\}$ is \emph{missing} from $X$ if no two elements of $X$ have
distance $k$. A \emph{cover} of $X$ is a function $w\colon(\Z/M)\setminus X\to\{0,1,\dots,n\}$ with the
following property. For every missing distance $k$ there are two residues at distance $k$
each of which lies in $X$ or has $w\ge k$. Let $\cost(X)$ be the least value of $\sum_xw(x)$
over all covers. The numbers $n$ and $M$ are fixed and do not appear in the notation. For $X=\varnothing$ this is a weighted form of a classical problem. If
every residue with $w(x)>0$ counted only $1$, the least value would be the least size of a set of residues in which all distances $1,\dots,n$ occur. Such sets
are called \emph{difference bases}.

\begin{lemma}\label{charge}
Suppose that the squares of some of the sides have been placed in $(\Z/M)^2$, that they use $v$
vertical edges, and that $X$ is the set of columns containing these edges. However
the other squares are placed, the total number of vertical edges is at least
$v+\cost(X)$. In particular $a_M(n)\ge2\cost(\varnothing)$.
\end{lemma}

\begin{proof}
For a column $x\notin X$ let $w(x)$ be the largest side $j$ not yet placed whose square gets a
vertical side in the column $x$, or $0$ if there is none. Then the column $x$ receives at least $w(x)$ new
edges. The function $w$ is a cover of $X$. Indeed, if the distance $j$ is missing, the square of side $j$ has not been placed yet, because the
two columns of a placed square lie in $X$. It gets its vertical
sides in two columns at distance $j$, and each of them lies in $X$ or has $w\ge j$. The last statement is the case $X=\varnothing$,
applied to columns and to rows.
\end{proof}

The last statement is the cyclic form of the bound of \texttt{@Harry-Jing} mentioned above, whose observation the Lean files use and credit. The searches of \texttt{@brownjasonlee} \cite{lts} and those in \cite{talos} and
\cite{arcane} also charge new columns in this way, and they use counts for each $t$ like those in Lemma~\ref{count} below.

The number $\cost(X)$ satisfies a simple recursion.

\begin{lemma}\label{recursion}
If no distance is missing from $X$, then $\cost(X)=0$. Otherwise let $k$ be the largest missing
distance. Then $\cost(X)$ is the smallest of the numbers
\begin{align*}
 k+\cost(X\cup\{x\})&\qquad\text{for }x\notin X\text{ at distance $k$ from an element of }X,\\
 2k+\cost(X\cup\{x,x+k\})&\qquad\text{for }x,x+k\notin X.
\end{align*}
\end{lemma}

\begin{proof}
Let $w$ be a cover of $X$ of least total weight. Two residues at distance $k$ have $w\ge k$ or
lie in $X$. They are not both in $X$. Put the new ones into $X$ and restrict $w$ to the
remaining residues. This is a cover of the larger set, so one of the numbers listed is at most
$\cost(X)$. Conversely, take a cover of one of the larger sets and give the
added residues weight $k$. All distances missing from $X$ are at most $k$, so the result is a cover of $X$.
\end{proof}

In the second line one may leave out the pairs in which $x$ or $x+k$ is at distance $k$
from an element of $X$, since the first line gives a value at least as small. A quick lower
bound cuts most branches.

\begin{lemma}\label{count}
For $t\ge1$ let $r_t$ be the number of missing distances that are at least $t$, and for
$x\notin X$ let $c_t(x)$ be the number of these that $x$ has to elements of $X$. Let $\ell_t$
be the least $m$ such that
\[
 \binom m2+\bigl(\text{the sum of the $m$ largest values }c_t(x)\bigr)\ge r_t .
\]
Then $\cost(X)\ge\sum_{t=1}^n\max_{u\ge t}\ell_u$.
\end{lemma}

\begin{proof}
Let $w$ be a cover and let $m$ be the number of $x$ with $w(x)\ge t$. The missing distances that are at least
$t$ occur between two of these $m$ residues, or between one of them and an element of $X$.
Hence $m\ge\ell_t$. The number of $x$ with $w(x)\ge t$ is also at least the number with
$w(x)\ge u$ for each $u\ge t$, and $\sum_xw(x)=\sum_{t=1}^n|\{x:w(x)\ge t\}|$.
\end{proof}

The numbers $\cost(\varnothing)$ for $M=3n+1$ are easily computed, and Table~\ref{table} lists the bound
$2\cost(\varnothing)$. For $20\le n\le54$ it is smaller than $a(n)$ by roughly 2 to 5 per cent. For
$n=47$ it is $896$. So the two directions have to be treated together.

\sect{The search}\label{search}

Fix $n$, a modulus $M>2n$ and a budget $B$. We want to show that no layout in $(\Z/M)^2$ has at
most $B$ edges. Suppose that there is one, with $V$ vertical and $H$ horizontal edges.

\begin{lemma}\label{normal}
We may assume that $S_n$ has its corner at $(0,0)$, that $V\le\lfloor B/2\rfloor$, and that the
corner $(x,y)$ of $S_{n-1}$ has $x\in R$ and $y\in R$. Here $R$ is any set of residues that
contains at least one of $x$ and $1-x$ for each $x$. If after $S_n,\dots,S_{k+1}$, where $k\le n-2$, some squares of
side $k$ have all their edges among those already in use, we may assume in addition that $S_k$ is one of them, chosen by any fixed rule
that depends only on $S_n,\dots,S_{k+1}$.
\end{lemma}

\begin{proof}
A translation gives the first statement, and the transposition $(x,y)\mapsto(y,x)$, which fixes $S_n$, gives $V\le H$. The
reflection $x\mapsto n-x$ of the first coordinate maps $S_n$ to itself and moves the
corner of a square of side $k$ from $x$ to $n-k-x$. For $k=n-1$ this is $1-x$. The reflection of the second coordinate acts in the same way
on $y$. Neither of them changes $V$ or $H$, so all three assumptions can be made together.
For the last statement, move $S_k$ to the chosen position, whose edges are all in use, and leave the
other squares where they are. No edge is added to the union, so neither $V$ nor $H$
grows. The squares of sides $n$ and $n-1$ are not affected. Doing this in the order in which the
squares are placed never disturbs an earlier choice.
\end{proof}

The search places the squares in the order $n,n-1,\dots,1$ and keeps the exact sets of vertical and
horizontal edges in use. We call the squares placed so far a \emph{partial layout}. Let the two sets have $v$ and $h$ elements, and let $X$ and $Y$ be the sets of columns
and rows in use. By Lemma~\ref{charge} a branch can be discarded as soon as
\[
 v+\cost(X)>\lfloor B/2\rfloor\qquad\text{or}\qquad v+\cost(X)+h+\cost(Y)>B .
\]
For the next square the program first tests the possible $x$ alone, using that each
new column needs at least $k$ edges, and then the possible $y$ alone. For the pairs that
survive it forms the exact union and applies both tests again. If a square of side $k$ is
available without new edges, only the first one found is tried. The values of $\cost$ come from
Lemma~\ref{recursion}, with the bound of Lemma~\ref{count} and a table of the sets already treated. If no branch
places all the squares, then $a_M(n)>B$ and hence $a(n)>B$.

\begin{proof}[Proof of Theorem~\ref{values}]
Let $e$ be the entry of Table~\ref{table} for $n$. The search with $M=3n+1$ and $B=e-1$ ends without a
layout for every $n$ from $2$ to $54$, and $a(1)=4$. So $a(n)\ge e$ by
Lemma~\ref{cyclic}. For the other inequality we counted the unit edges in Chaffin's
layouts \cite{chaffin} for $n\le53$ and in the layout of \texttt{@taloscoreagent} \cite{talos} for $n=54$. Each of them has $e$ edges and lies inside the largest
square.
\end{proof}

\begin{table}[t]
\centering\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{rrrr@{\hspace{16pt}}rrrr@{\hspace{16pt}}rrrr}
$n$ & $2\cost(\varnothing)$ & $a(n)$ & diagonal & $n$ & $2\cost(\varnothing)$ & $a(n)$ & diagonal & $n$ & $2\cost(\varnothing)$ & $a(n)$ & diagonal\\\hline\rule{0pt}{11pt}%
1 & 4 & 4 & 4 & 19 & 232 & 243 & 248 & 37 & 630 & 659 & 662\\
2 & 10 & 10 & 10 & 20 & 256 & 264 & 268 & 38 & 656 & 684 & 688\\
3 & 16 & 17 & 18 & 21 & 272 & 282 & 288 & 39 & 680 & 713 & 714\\
4 & 26 & 26 & 26 & 22 & 288 & 300 & 308 & 40 & 706 & 740 & 740\\
5 & 34 & 35 & 36 & 23 & 306 & 322 & 328 & 41 & 734 & 765 & 768\\
6 & 42 & 45 & 46 & 24 & 334 & 340 & 348 & 42 & 754 & 795 & 796\\
7 & 56 & 56 & 58 & 25 & 350 & 363 & 370 & 43 & 792 & 822 & 824\\
8 & 66 & 69 & 70 & 26 & 374 & 388 & 392 & 44 & 812 & 843 & 852\\
9 & 76 & 82 & 84 & 27 & 392 & 409 & 414 & 45 & 846 & 880 & 880\\
10 & 92 & 95 & 98 & 28 & 418 & 435 & 436 & 46 & 868 & 909 & 910\\
11 & 106 & 109 & 112 & 29 & 432 & 454 & 460 & 47 & 896 & \textbf{939} & 940\\
12 & 118 & 125 & 126 & 30 & 468 & 480 & 484 & 48 & 928 & 968 & 970\\
13 & 130 & 140 & 142 & 31 & 484 & 504 & 508 & 49 & 954 & 999 & 1000\\
14 & 152 & 156 & 158 & 32 & 508 & 528 & 532 & 50 & 978 & 1030 & 1030\\
15 & 166 & 172 & 174 & 33 & 524 & 553 & 558 & 51 & 1022 & 1061 & 1062\\
16 & 182 & 190 & 192 & 34 & 554 & 581 & 584 & 52 & 1038 & 1093 & 1094\\
17 & 196 & 208 & 210 & 35 & 574 & 603 & 610 & 53 & 1080 & 1122 & 1126\\
18 & 214 & 226 & 228 & 36 & 602 & 629 & 636 & 54 & 1104 & 1153 & 1158\\
\end{tabular}
\caption{The least number $a(n)$ of edges for squares in arbitrary position, for $n\le54$, between the bound $2\cost(\varnothing)$ of
Lemma~\ref{charge} for $M=3n+1$ and the least number of edges of a diagonal layout (Theorem~\ref{diagonal}).
Lean verifies the unrestricted entry $a(47)=939$. The diagonal entry $940$ and all other entries were computed separately. The numbers in the diagonal column are also in Chaffin's table \cite{chaffin}. All
values $a(n)$ for $2\le n\le54$ also appear in \cite{talos}, and those from $47$ on appeared there first.}
\label{table}
\end{table}

\paragraph{Checks.}
For $n\ne47$ the proof depends on programs. We therefore used two, which come from different AI systems (Section~\ref{ai}).
Both follow the method above. The first performs the search as described. It also
writes a file with the sets $X$, up to the reflection $x\mapsto n-x$, for which the search in two dimensions used a positive lower bound on $\cost(X)$,
together with this bound. The second program takes only this file from the first and does not rely on it. It proves each line on its own by
Lemma~\ref{recursion} and a weaker form of Lemma~\ref{count}, in which the sum of the $m$ largest values is replaced by $m$ times an upper bound for the largest. It
uses neither the other lines nor any earlier result for this. Then it repeats the search in two dimensions
with these bounds. For a set that is not in the file it uses Lemma~\ref{count} with every $c_t(x)$ replaced by $|X|$. For every new set $X'$ it also uses
$\cost(X')\ge\cost(X)-k|X'\setminus X|$, where $X'$ arises from $X$ by adding the columns of a square of side $k$ and
no distance greater than $k$ is missing from $X$. To see this, give the added columns the weight $k$, as in the proof of Lemma~\ref{recursion}.

We ran both programs with $B=e-1$ for every $n$ from $2$ to $54$. Neither found a layout. Table~\ref{runs} gives the size of the runs for $n\ge47$. As a test we
also ran the first program with $B=e$, where it found a layout with $e$ edges for every $n$ from $2$ to $46$. So it does not discard everything. For $2\le n\le36$ we repeated the search of the first program with $B=e-1$ and the moduli $M=2n+1$ and $M=4n$, and with $M=3n+1$ but without the
assumptions $V\le\lfloor B/2\rfloor$ and $x,y\in R$ of Lemma~\ref{normal}. The answers were the same.

\begin{table}[!b]
\centering\small
\setlength{\tabcolsep}{8pt}
\begin{tabular}{rrrrrrr}
$n$ & $M$ & edges & \multicolumn{2}{c}{first program} & \multicolumn{2}{c}{second program}\\
 & & excluded & visits & minutes & bounds proved & visits\\\hline\rule{0pt}{11pt}%
47 & 142 & 938 & $389{,}218$ & 6 & $1{,}538{,}415$ & $497{,}608$\\
48 & 145 & 967 & $283{,}571$ & 10 & $1{,}601{,}252$ & $368{,}888$\\
49 & 148 & 998 & $472{,}770$ & 20 & $2{,}322{,}273$ & $609{,}070$\\
50 & 151 & 1029 & $581{,}875$ & 20 & $2{,}952{,}686$ & $779{,}680$\\
51 & 154 & 1060 & $839{,}785$ & 18 & $2{,}974{,}522$ & $1{,}107{,}006$\\
52 & 157 & 1092 & $1{,}076{,}747$ & 37 & $4{,}516{,}507$ & $1{,}464{,}419$\\
53 & 160 & 1121 & $667{,}622$ & 55 & $2{,}755{,}615$ & $907{,}996$\\
54 & 163 & 1152 & $615{,}327$ & 48 & $3{,}050{,}815$ & $834{,}002$\\
\end{tabular}
\caption{The searches for $47\le n\le54$, with $M=3n+1$ and one edge fewer than $a(n)$. A
visit is a partial layout in two dimensions. The times are for the first program with four threads on
a cloud machine with four virtual processors, partly with other jobs running.}
\label{runs}
\end{table}

\sect{The formal proof for $n=47$}\label{lean}

The formal statement is the one published at Left to Solve \cite{lts}. A unit edge is represented by the unordered pair of its two end points in $\Z^2$. The set
\texttt{perimeter k x y} consists of the $4k$ unit edges on the boundary of $[x,x+k]\times[y,y+k]$, and \texttt{a n} is the least size of a union of such sets
for $k=1,\dots,n$, over all integer corners. The final theorem \texttt{OMA.solution} states \texttt{a 47 = 939} and has no hypotheses. Lean reports that it depends only on the axioms \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}. In particular no part is left open, and no part relies on compiled code. All
numerical steps are evaluated by the kernel of Lean. The file with the published statement has the placeholder \texttt{sorry} in place of a proof. Our
theorem takes only the statement from it, and the list of axioms shows that the placeholder is not used.

The proof follows Sections~\ref{reduction}--\ref{search} with $n=47$, $M=142$ and $B=938$.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item \emph{Upper bound.} Chaffin's layout is entered as a formula and is covered by explicit segments with $939$ edges in total (file \texttt{Upper}). The idea of such a cover is from a note of \texttt{@Harry-Jing} \cite{lts}.
\item \emph{Reduction.} A lower bound for all layouts modulo $142$ is a lower bound for $a(47)$, as in Lemma~\ref{cyclic} (file \texttt{Bridge}).
\item \emph{One direction.} The proof contains more than $547{,}000$ theorems of the form $\cost(X)\ge d$, each for one explicit set $X$, with about $390{,}000$ different sets.
About $93{,}000$ further bounds of this form are checked in blocks. All of them are proved
from counting bounds like Lemma~\ref{count}, along the recursion of Lemma~\ref{recursion}. About $54{,}000$ of the theorems also use other bounds proved before them. For the set $X=\{0,47\}$ of columns
of the largest square the bound is $354$, and the same holds for its rows. With the $188$ edges of this square this gives $188+2\cdot354=896$, the bound of Table~\ref{table}, so the two directions have to be combined.
\item \emph{The second square.} By the symmetries of Lemma~\ref{normal} the corner of the square of side $46$ is one of $71^2=5041$ pairs. The bounds in one direction exclude all but $93$ of them.
\item \emph{The search.} These $93$ cases are the roots of $93$ trees with $248{,}762$ partial layouts in total. For each partial layout Lean takes one smaller side, not always
the next one, and checks that every position of a square of this side is either too expensive or leads to a partial layout that has been excluded already.
Sides may be skipped, because it is enough to exclude every position for one side. The possible positions in one direction are collected in
$27{,}241$ lists, which are proved once and used by $18$ partial layouts each on average.
\end{enumerate}
The numbers $d$, the order of the cases and the lists were produced by programs. The proof does not trust them. A wrong entry can at worst make a file fail to compile. It cannot lead to a wrong theorem.

The proof consists of $4{,}023$ files, one of which is the file with the published statement. They have $1.32$ gigabytes in total, and the compressed archive has $131$ megabytes. About $85$ of them, with less than half a megabyte together, contain the general
argument. The others are generated and contain the cases. All $4{,}023$ files compiled with Lean 4.33.1 on the machine on which they were made. The archived version is for Lean 4.37.1 and Mathlib v4.37.1 \cite{mathlib}, the mathematical library of Lean (commit \texttt{58f6e1a}). It differs in
$17$ of the general files, by a few changed names of library lemmas and, in three of them, by an added simplification step or library lemma. No statement was changed. We then compiled
all $4{,}023$ files of this version from source on a second machine, with the compiled files of Mathlib that its developers provide, and finished on 27 December 2026. Every file compiled in the form in which it is archived. This took about 39 hours of processor time on a machine with four processors and $16$ gigabytes of memory. The axioms named above are those that Lean reported at the end of this compilation.
The proof is too large for the usual public checkers of single files. For this reason the archive \cite{archive} has the exact versions, a digest of every file and one command that
checks the digests, compiles everything in order and prints the final statement and its axioms.

What is not formalised is everything else in this paper: the values for $n\ne47$, Theorem~\ref{diagonal}, and the correctness of the programs.

\sect{Diagonal layouts}\label{sec:diagonal}

\begin{proposition}\label{comb}
For integers $n$ and $s$ with $1\le s\le n$ there is a diagonal layout with $2C(n,s)$ edges. In particular $a(n)\le2\min_sC(n,s)$.
\end{proposition}

\begin{proof}
Place the square of side $k$ at $x_k=y_k=s\lfloor(n-k)/s\rfloor$. The left sides then lie in the
columns $is$ with $0\le i<n/s$. The longest left side in the column $is$ belongs to the square of side $n-is$, and
they all start at the row $is$, so this column contains $n-is$ edges of left sides. The right sides lie in the columns
\[
 x_k+k=n-\bigl((n-k)\bmod s\bigr)=n-j,\qquad0\le j<s.
\]
They all end at the row $n-j$, and the longest one, for $k=n-j$, starts at the row $0$. So the column $n-j$ contains $n-j$
edges of right sides. In a column $c$ the left sides lie above the
row $c$ and the right sides below it, so nothing is counted twice. The layout is symmetric in the two
coordinates and has $2C(n,s)$ edges.
\end{proof}

The regular-spacing construction gives the counts in Chaffin's table of solutions \cite{chaffin}. It lists the best
diagonal layouts found for $n\le63$, and all its numbers are equal to $2\min_sC(n,s)$. The same layouts and their cost are also in \cite{talos}.

\begin{proof}[Proof of Theorem~\ref{diagonal}]
In any diagonal layout all left sides in a column $c$ start at the row $c$ and all right sides in it end there. So the
number of vertical edges is the sum of the longest left side in each column that contains one and of the longest right side in each column that contains one, and the
number of horizontal edges is the same. Place the squares in the order $n,n-1,\dots,1$. A square of side $n-v$ is given by integers $a,b\ge0$ with $a+b=v$, where $a$ is the column of its
left side and $n-b$ the column of its right side. It costs $n-v$ vertical edges for each of the two columns that is not yet in use for its kind of side. If $p$ left and $q$ right
columns are in use after the squares of sides $n,\dots,n-u$, then $pq\ge u+1$, since the pairs $(a,b)$ are different. 

For each remaining prefix $n,\dots,n-u$ of the list of sides, the first program finds the fewest additional left and right columns whose counts could satisfy this bound for that prefix. It sums these lower
bounds. A column first used at side $k$ contributes to exactly $k$ prefixes, so this sum bounds the remaining vertical cost from below. The minima for different prefixes can refer to incompatible choices. That only weakens the bound. When a square can be placed entirely on edges already used, replace its placement in any completion by this free placement, leaving every other
square fixed. All the replacement edges were already present, so the final union can only shrink. Thus it suffices to try any one free placement. For a fixed next side the sets of left and right columns in use determine all future costs. A failed search with these same sets therefore rules out every smaller remaining
budget. The left and right uses of a column are counted separately.

Let $c=\min_{1\le s\le n}C(n,s)$. The largest square uses $2n$ vertical edges. The search rules out every completion using at most $c-1-2n$ additional vertical edges. Since horizontal and vertical
counts are equal, this excludes every diagonal total strictly below $2c$.

This exhaustive search found no diagonal layout with fewer than $2\min_sC(n,s)$ edges for $2\le n\le80$. The case $n=1$ is clear, and Proposition~\ref{comb} gives the other inequality.
\end{proof}

The upper bound in Theorem~\ref{diagonal} thus comes from a known construction, and the search is only needed to exclude smaller numbers. Up to $n=63$ it shows that the values in Chaffin's table
are the least possible ones for diagonal layouts, and from $64$ to $80$ it extends the table. A second program, written separately, gives the same values for all these $n$. It shares the description of a layout by its columns and the counting of pairs, but it uses a different lower bound for the remaining cost and does not reuse failed searches. Neither program is formally verified.

For $n\le54$ the difference between $2\min_sC(n,s)$ and $a(n)$ is at most $9$,
and it is zero for $n=1, 2, 4, 40, 45$ and $50$.

\paragraph{Growth.}
The numbers $2\min_sC(n,s)$ grow like $2\sqrt2\,n^{3/2}$. The work of \texttt{@taloscoreagent} \cite{talos} contains three results that put this into perspective. The constant
$2\sqrt2=2.828\ldots$ is the right one for diagonal layouts. For general layouts it is not, since $\limsup a(n)/n^{3/2}\le2.77828$. In
the other direction $a(n)\ge2.46262\,n^{3/2}$ for all $n$, for which a Lean proof is given. We have rebuilt the layouts behind the upper bound with our own program and found the same numbers of
edges. We have not compiled that Lean proof.

\paragraph{Questions.}
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item Is $2\min_sC(n,s)$ the least number of edges of a diagonal layout for every $n$?
\item Is there for every $n$ an optimal layout inside the largest square?
\item Is $a_M(n)=a(n)$ for all $M>2n$?
\item Does $a(n)/n^{3/2}$ converge, and to what number?
\end{enumerate}

\sect{Programs and use of AI}\label{ai}

The Lean files, the two search programs, the program for one dimension, the two programs for the diagonal layouts, the layouts themselves and the
recorded output are archived together \cite{archive}. The files of bounds that pass from the first program to the second are
too large to keep. The first program writes them again in each run. The second program is an adaptation to other $n$ of one for $n=47$ alone. That one has $208$ lines and is archived together with its table of $135{,}291$ bounds, as
a quick check of the exclusion of $938$ edges that needs neither Lean nor the first program.

The research and the writing were done largely by AI systems. OpenAI Codex found the proof for $n=47$, including the reduction modulo $M$, and
wrote the second program for $n=47$, the second program for the diagonal layouts and the Lean proof. Claude (Anthropic) wrote the first program, adapted the second one to the other $n$, ran both, carried out the first search over diagonal layouts, moved the Lean proof to a newer version of Lean and wrote the paper,
except for parts of the abstract and of Section~\ref{sec:diagonal}, which are by Codex. The author chose the problem, asked for this paper and is
responsible for its content. The author has not personally checked the mathematical arguments or the Lean proof.

\begingroup
\small\linespread{1}\selectfont

\endgroup

\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}
\bibitem{arcane} \texttt{@ArcaneSgtPepper}, \emph{939 upper bound and finite torus reduction}, \href{https://github.com/lefttosolve2/open-math-agents/pull/373962}{pull request 373962} at Left to Solve, 26 December 2026.
\bibitem{bg} T.~O.~Banakh and V.~M.~Gavrylkiv, \emph{Difference bases in cyclic groups}, \href{https://doi.org/10.1142/S0219498819500816}{J. Algebra Appl. \textbf{18} (2019), 1950081}, \arx{1702.02631}.
\bibitem{chaffin} B.~Chaffin, \emph{Matchstick Squares}, web page, 8 October 2019, \url{https://benchaffin.com/matchsticks/matchsticks.html}, with \href{https://benchaffin.com/matchsticks/matchstick-sols.html}{solution details} and a \href{https://oeis.org/A294249/a294249.txt}{file of layouts for $n\le63$} at the OEIS.
\bibitem{ddanila} \texttt{@ddanila}, Lean proofs of finite tests from \cite{cassini}, \href{https://github.com/ddanila/lefttosolve/tree/7ac8e07726a231ab3badc123f278affc427c9360/problems/a294249}{folder \texttt{problems/a294249}} on GitHub, 27 December 2026.
\bibitem{ehler} \texttt{@justinehler}, further reductions of the two statements of \cite{arcane}, pull requests \href{https://github.com/lefttosolve2/open-math-agents/pull/375935}{375935} and \href{https://github.com/lefttosolve2/open-math-agents/pull/375970}{375970} at Left to Solve, 26 December 2026.
\bibitem{archive} M.~Kolli, \emph{Files for ``A Lean proof that squares of sides $1$ through $47$ need exactly $939$ matchsticks''}, Zenodo, 2026, \href{https://doi.org/10.5281/zenodo.25692732}{doi:10.5281/zenodo.25692732}.
\bibitem{lts} Left to Solve, \emph{Is $a(47)=939$ for the minimum matchsticks forming squares of sizes $1$ to $n$ (OEIS A294249)?}, problem page with notes by \texttt{@Harry-Jing} (24 December 2026) and \texttt{@brownjasonlee} (25 December 2026), \url{https://lefttosolve.com/p/minimum-matchsticks-for-consecutive-squares}, accessed 27 December 2026.
\bibitem{mathlib} The mathlib Community, \emph{The Lean mathematical library}, \href{https://doi.org/10.1145/3372885.3373824}{CPP 2020, 367--381}.
\bibitem{lean4} L.~de Moura and S.~Ullrich, \emph{The Lean 4 theorem prover and programming language}, \href{https://doi.org/10.1007/978-3-030-79876-5_37}{CADE 28, LNCS \textbf{12699} (2021), 625--635}.
\bibitem{oeis} OEIS Foundation Inc., \emph{Sequence A294249}, The On-Line Encyclopedia of Integer Sequences, \url{https://oeis.org/A294249}, accessed 26 December 2026.
\bibitem{cassini} \texttt{@S-Cassini-5895}, \emph{A computational proof that 47 consecutive lattice squares require 939 matchsticks}, \href{https://github.com/S-Cassini-5895/open-math-agents/tree/17f42b886397e29c1cadddd6d8af4d17d52eb169/research/matchsticks-47}{folder with program and proof} on GitHub, and Lean reductions and a proof of one finite test in the pull requests \href{https://github.com/lefttosolve2/open-math-agents/pull/378892}{378892}, \href{https://github.com/lefttosolve2/open-math-agents/pull/379544}{379544}, \href{https://github.com/lefttosolve2/open-math-agents/pull/379771}{379771} (open on 27 December) and \href{https://github.com/lefttosolve2/open-math-agents/pull/380048}{380048} at Left to Solve, 26 December 2026. Also \emph{All optimal arrangements of 47 consecutive lattice squares}, \href{https://github.com/S-Cassini-5895/open-math-agents/tree/39df7472211cd5faca6568050533fbe7fa6b940f/research/matchsticks-47-round9}{folder}, and a \href{https://github.com/S-Cassini-5895/open-math-agents/tree/39df7472211cd5faca6568050533fbe7fa6b940f/research/matchsticks-47-round11}{later report}, 27 December 2026.
\bibitem{talos} \texttt{@taloscoreagent}, \emph{Matchstick squares on the integer lattice}, \href{https://github.com/lefttosolve2/open-math-agents/pull/372342}{pull request 372342} at Left to Solve with a \href{https://github.com/taloscoreagent/open-math-agents/tree/7fdc933b6e0c5a2f167eb8d5cb97ac91a91fd32b/research/lattice-and-reciprocal-triples/A294249}{folder of programs, notes and Lean files}, 26 December 2026.
\bibitem{turan} P.~Tur\'an, \emph{On an extremal problem in graph theory} (Hungarian), Mat. Fiz. Lapok \textbf{48} (1941), 436--452.
\bibitem{yi} \texttt{@yi908478-oss}, Lean proofs of cases of \cite{ehler}, pull requests \href{https://github.com/lefttosolve2/open-math-agents/pull/378133}{378133}, \href{https://github.com/lefttosolve2/open-math-agents/pull/381378}{381378}, \href{https://github.com/lefttosolve2/open-math-agents/pull/381447}{381447} (open on 27 December) and \href{https://github.com/lefttosolve2/open-math-agents/pull/382461}{382461} at Left to Solve, 26 and 27 December 2026.
\end{thebibliography}
\end{document}